\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}

\newtheorem{definition}{Definition}[section]
\newtheorem{proposition}[definition]{Proposition}

\newtheorem{example}[definition]{Example}

\title{Cyclic Marginalization, Conditioning, and State Splitting via the Cyclic Category $\Lambda$}
\author{Naoya Suzuki}
\date{\today}

\begin{document}

\maketitle

\begin{abstract}
We formulate conceptual operations on non-negative weights and probability simplices over finite cyclic index sets, inspired by Connes's cyclic category $\Lambda$ rather than empirical data analysis or statistical inference. Specifically, we introduce an adjacent-absorption notion of \emph{cyclic marginalization}, a subset-restriction and renormalization notion of \emph{cyclic conditioning}, and a uniform \emph{state-splitting} operation corresponding to codegeneracy maps. We examine mass preservation, equivariance and non-commutativity under cyclic shifts, and the behavior of compositions between splitting and marginalization on small state spaces.
\end{abstract}

\section{Introduction}

Standard discrete probability and mathematical statistics treat finite state spaces as unstructured index sets, where marginalization sums over omitted coordinates and conditioning restricts to an event followed by normalization. When we instead start from a cyclic symmetry structure---exemplified by Connes's cyclic category $\Lambda$, which augments the simplex category $\Delta$ with cyclic shifts and orientation/reversal relations---the interplay between dimension-changing maps and cyclic rotations produces structural asymmetries absent from unordered state spaces.

This note is purely conceptual and exploratory. Rather than targeting applied estimation or decision procedures, we translate basic cyclic and simplicial operations into maps on non-negative weight cones and probability simplices, and inspect where exact equivariance holds or fails.

\section{Cyclic Indices, Weight Cones, and Probability Simplices}

For each integer $n \ge 0$, let the cyclic index set be
\[
I_n := \mathbb{Z}/(n+1)\mathbb{Z} = \{0, 1, \dots, n\},
\]
with all index arithmetic taken modulo $n+1$.

\begin{definition}[Weight cones, simplices, and cyclic shifts]
For $n \ge 0$:
\begin{enumerate}
    \item The \emph{non-negative weight cone} is $W_n := \mathbb{R}_{\ge 0}^{n+1}$. For $w = (w_0, w_1, \dots, w_n) \in W_n$, define its total mass by $S(w) := \sum_{i=0}^n w_i$.
    \item The \emph{probability simplex} is $\Delta^n := \{p \in W_n \mid S(p) = 1\}$. On the positive cone $W_n^+ := \mathbb{R}_{>0}^{n+1}$, the normalization map is $\nu_n : W_n^+ \to \Delta^n$, $\nu_n(w) := S(w)^{-1} w$.
    \item The \emph{cyclic shift} $\tau_n : W_n \to W_n$ is defined by
    \[
    (\tau_n w)_i := w_{i-1} \qquad (i \in I_n).
    \]
    It satisfies $\tau_n^{n+1} = \mathrm{id}_{W_n}$ and preserves $S(w)$, hence restricts to $\tau_n|_{\Delta^n} : \Delta^n \to \Delta^n$.
\end{enumerate}
\end{definition}

In statistical terms, $I_n$ represents $n+1$ mutually exclusive states arranged around a circle, $W_n$ represents unnormalized non-negative weights (relative masses), and $\Delta^n$ represents probability distributions on $I_n$.

\section{Cyclic Marginalization and Cyclic Conditioning}

\subsection{Adjacent-Absorption Cyclic Marginalization}

In the simplex category $\Delta$, a face map drops a vertex to lower the dimension from $n$ to $n-1$. In a cyclic setting, we interpret removing state $k \in I_n$ as transferring its weight to the next cyclic state $k+1 \in I_n$ before dropping the coordinate slot.

\begin{definition}[Cyclic marginalization]
Let $n \ge 1$ and $k \in I_n$. Define an intermediate map $\tilde{\mu}_{n,k} : W_n \to W_n$ by
\[
(\tilde{\mu}_{n,k}(w))_j :=
\begin{cases}
0 & \text{if } j = k, \\
w_j + w_k & \text{if } j = k+1, \\
w_j & \text{otherwise},
\end{cases}
\]
where indices are read modulo $n+1$. Let $\mu_{n,k} : W_n \to W_{n-1}$ be the map obtained by deleting the $k$-th (zero) entry of $\tilde{\mu}_{n,k}(w)$ and relabeling the remaining $n$ entries as indices $0, 1, \dots, n-1$ of $I_{n-1}$.
\end{definition}

\begin{proposition}[Mass conservation]
For every $n \ge 1$, $k \in I_n$, and $w \in W_n$, we have $S(\mu_{n,k}(w)) = S(w)$. In particular, $\mu_{n,k}$ restricts to a map $\mu_{n,k}|_{\Delta^n} : \Delta^n \to \Delta^{n-1}$.
\end{proposition}

\begin{proof}
Since $n \ge 1$, we have $k+1 \not\equiv k \pmod{n+1}$. Replacing $w_k$ by $0$ and adding $w_k$ to the $(k+1)$-st coordinate preserves the sum of entries, and removing a zero entry does not change the sum. Non-negativity is immediate.
\end{proof}

\subsection{Cyclic Conditioning via Subset Restriction}

Let $\emptyset \neq A \subseteq I_n$ be a non-empty subset of states, viewed as a conditioning event.

\begin{definition}[Restriction and cyclic conditioning]
For $\emptyset \neq A \subseteq I_n$ and $w \in W_n$, define the \emph{restricted weight} $\rho_A(w) \in W_n$ by
\[
(\rho_A(w))_i :=
\begin{cases}
w_i & \text{if } i \in A, \\
0 & \text{if } i \notin A.
\end{cases}
\]
Whenever $S(\rho_A(w)) = \sum_{i \in A} w_i > 0$, define the \emph{cyclically conditioned distribution} $\kappa_A(w) \in \Delta^n$ by
\[
\kappa_A(w) := \frac{1}{\sum_{i \in A} w_i}\,\rho_A(w).
\]
\end{definition}

For a subset $A \subseteq I_n$, define $\tau_n(A) := \{i + 1 \mid i \in A\} \subseteq I_n$.

\begin{proposition}[Shift equivariance of cyclic conditioning]\label{prop:cond-equiv}
Let $\emptyset \neq A \subseteq I_n$ and $w \in W_n$ with $\sum_{i \in A} w_i > 0$. Then $\sum_{j \in \tau_n(A)} (\tau_n w)_j > 0$ and
\[
\kappa_{\tau_n(A)}(\tau_n w) = \tau_n(\kappa_A(w)).
\]
\end{proposition}

\begin{proof}
Since $\tau_n$ permutes coordinates by $i \mapsto i+1 \pmod{n+1}$, we have $\rho_{\tau_n(A)}(\tau_n w) = \tau_n(\rho_A(w))$ and $\sum_{j \in \tau_n(A)} (\tau_n w)_j = \sum_{i \in A} w_i$. Linearity of $\tau_n$ yields the claim.
\end{proof}

\section{Uniform State Splitting and Relation to $\Lambda$}

In Connes's cyclic category $\Lambda$, codegeneracy maps $\sigma_j : [n] \to [n+1]$ ($0 \le j \le n$) duplicate a vertex and interact with the cyclic generator $\tau_n$ via $\sigma_j \tau_n = \tau_{n+1} \sigma_{j-1}$ for $1 \le j \le n$. Translating this into a mass-preserving operation on weights gives a uniform splitting of state $j$ into two adjacent slots.

\begin{definition}[Uniform state splitting]
For $n \ge 0$ and $j \in I_n$, define $\sigma_{n,j} : W_n \to W_{n+1}$ by
\[
(\sigma_{n,j}(w))_i :=
\begin{cases}
w_i & \text{if } 0 \le i \le j-1, \\
\frac{1}{2}w_j & \text{if } i = j \text{ or } i = j+1, \\
w_{i-1} & \text{if } j+2 \le i \le n+1.
\end{cases}
\]
\end{definition}

\begin{proposition}[Basic properties of uniform splitting]
For $n \ge 0$ and $w \in W_n$:
\begin{enumerate}
    \item Each $\sigma_{n,j}$ is linear and satisfies $S(\sigma_{n,j}(w)) = S(w)$, hence induces $\sigma_{n,j}|_{\Delta^n} : \Delta^n \to \Delta^{n+1}$.
    \item For $1 \le j \le n$, we have $\sigma_{n,j}(\tau_n w) = \tau_{n+1}(\sigma_{n,j-1}(w))$. For $j = 0$, boundary wrapping gives
    \[
    \sigma_{n,0}(\tau_n w) = \left(\frac{1}{2}w_n, \frac{1}{2}w_n, w_0, \dots, w_{n-1}\right), \qquad
    \tau_{n+1}(\sigma_{n,n}(w)) = \left(\frac{1}{2}w_n, w_0, \dots, w_{n-1}, \frac{1}{2}w_n\right).
    \]
    \item For every $j \in I_n$, eliminating the first split slot recovers $w$:
    \[
    (\mu_{n+1,j} \circ \sigma_{n,j})(w) = w,
    \]
    whereas for $n \ge 1$, eliminating the second split slot $\mu_{n+1,j+1}$ (with $j+1 \in I_{n+1}$) transfers $\frac{1}{2}w_j$ to the subsequent cyclic position and generally does not recover $w$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Summing the components gives $\sum_{i=0}^{j-1} w_i + \frac{1}{2}w_j + \frac{1}{2}w_j + \sum_{i=j+2}^{n+1} w_{i-1} = S(w)$.

(2) For $1 \le j \le n$, $(\tau_n w)_j = w_{j-1}$ splits into $\frac{1}{2}w_{j-1}$ at indices $j$ and $j+1$ on both sides. For $j=0$, direct evaluation gives the two expressions.

(3) In $\sigma_{n,j}(w)$, indices $j$ and $j+1$ each carry $\frac{1}{2}w_j$. Applying $\mu_{n+1,j}$ adds the $j$-th entry to the $(j+1)$-st entry to obtain $w_j$ and deletes the $j$-th entry, restoring $w$. For $n \ge 1$, applying $\mu_{n+1,j+1}$ adds the $(j+1)$-st entry to the $(j+2)$-nd entry (modulo $n+2$), leaving $\frac{1}{2}w_j$ at index $j$ and shifting half of the split mass forward.
\end{proof}

\section{Small-Dimensional Examples}

\begin{example}[Non-commutativity of shift and marginalization on $\Delta^2$]
Let $p = (0.2, 0.5, 0.3) \in \Delta^2$. Marginalizing state $0$ yields
\[
\mu_{2,0}(0.2, 0.5, 0.3) = (0.2 + 0.5, 0.3) = (0.7, 0.3) \in \Delta^1.
\]
Comparing the two orders of shifting and marginalizing at index $0$:
\begin{align*}
(\mu_{2,0} \circ \tau_2)(0.2, 0.5, 0.3) &= \mu_{2,0}(0.3, 0.2, 0.5) = (0.5, 0.5), \\
(\tau_1 \circ \mu_{2,0})(0.2, 0.5, 0.3) &= \tau_1(0.7, 0.3) = (0.3, 0.7).
\end{align*}
Thus $\mu_{2,0} \circ \tau_2 \neq \tau_1 \circ \mu_{2,0}$ in general.
\end{example}

\begin{example}[Shift equivariance of cyclic conditioning on $\Delta^2$]
For $p = (0.2, 0.5, 0.3) \in \Delta^2$ and $A = \{0, 1\}$, we have $S(\rho_A(p)) = 0.7$ and
\[
\kappa_{\{0,1\}}(p) = \left(\frac{2}{7}, \frac{5}{7}, 0\right), \qquad
\tau_2(\kappa_{\{0,1\}}(p)) = \left(0, \frac{2}{7}, \frac{5}{7}\right).
\]
On the other hand, $\tau_2(p) = (0.3, 0.2, 0.5)$ and $\tau_2(\{0,1\}) = \{1, 2\}$, giving
\[
\kappa_{\{1,2\}}(\tau_2(p)) = \left(0, \frac{2}{7}, \frac{5}{7}\right),
\]
in agreement with Proposition~\ref{prop:cond-equiv}.
\end{example}

\begin{example}[Splitting and re-marginalization from $\Delta^1$ to $\Delta^2$]
Let $q = (0.4, 0.6) \in \Delta^1$. Splitting state $0$ via $\sigma_{1,0}$ gives $\sigma_{1,0}(0.4, 0.6) = (0.2, 0.2, 0.6) \in \Delta^2$. Applying $\mu_{2,k}$ for $k = 0, 1, 2$ gives:
\begin{align*}
\mu_{2,0}(0.2, 0.2, 0.6) &= (0.4, 0.6) = q, \\
\mu_{2,1}(0.2, 0.2, 0.6) &= (0.2, 0.8), \\
\mu_{2,2}(0.2, 0.2, 0.6) &= (0.8, 0.2).
\end{align*}
Only $k = 0$ (deleting the first split component) recovers $q$ directly.
\end{example}

\section{Outlook}

Future steps include relating $\mu_{n,k}$ and $\sigma_{n,j}$ more systematically to morphisms and opposite/dual structures in $\Lambda$, analyzing non-commutativity when cyclic marginalization and cyclic conditioning are composed, and testing whether canonical obstructions or invariants arise across dimensions.

\end{document}